\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.0in,top=1in,bottom=1in,headheight=15pt,headsep=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype}
\usepackage{tikz,xcolor,fancyhdr}
\usepackage{booktabs}
\usepackage{hyperref}
\definecolor{ink}{HTML}{173449}
\definecolor{teal}{HTML}{006B68}
\definecolor{rust}{HTML}{AA451C}
\definecolor{grid}{HTML}{8A9DA7}
\definecolor{oddcell}{HTML}{E6EFF5}
\definecolor{evencell}{HTML}{F7EEDC}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdftitle={Skew blocks and 1324-avoiding permutations}}
\newcommand{\runtitle}{}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Av}{\operatorname{Av}}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{\color{ink}#1}\enspace}
\newcommand{\heading}[1]{\par\noindent{\large\bfseries\color{ink}#1}\par\medskip}
\newcommand{\pointA}[2]{\fill[teal] (#1,#2) circle[radius=2.7pt];}
\newcommand{\pointB}[2]{\fill[rust] (#1,#2) ++(-2.35pt,-2.35pt) rectangle ++(4.7pt,4.7pt);}
\newcommand{\shaded}[5]{\fill[#1] (#2,#3) rectangle (#4,#5);}
\newcommand{\nextpage}[1]{\newpage\renewcommand{\runtitle}{#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Fig}[2]{\par\noindent\begin{minipage}{\linewidth}\small\textbf{\color{ink}Figure #1.}\enspace #2\end{minipage}\par\smallskip}
\newcommand{\cx}[1]{\textcolor{teal}{#1}}
\begin{document}
\thispagestyle{plain}
\noindent{\small\color{teal}\textsc{Proofs and People}\quad$\cdot$\quad Proposed proof for review
\hfill 14 December 2026}
\par\vspace{6pt}
\noindent{\LARGE\bfseries\color{ink}Skew blocks and $1324$-avoiding permutations\par}
\vspace{3pt}
\noindent{\large\color{teal}Nonrationality by a reversible staircase construction\par}
\vspace{9pt}
\noindent\textbf{Abstract.}
We prove that the ordinary generating function $A$ for $1324$-avoiding
permutations is nonrational, answering a question of Mikl\'os B\'ona.
We give a length-preserving injection from avoiders with two skew
blocks to avoiders with one. A second injection joins any number of blocks
at the cost of a single entry and gives $A(\rho)<4/3$ at the radius of
convergence. Both constructions combine staircase griddings. The maxima of
the input blocks allow us to recover the blocks after all grid lines have
been erased. The argument extends to simultaneous avoidance of a family
of patterns $1\oplus\tau\oplus1$ with sum indecomposable middle $\tau$
of length at least two.

\medskip
\pdfbookmark[1]{1  The question}{sec1}
\heading{1\quad The question}
\noindent
A permutation \emph{contains} a pattern $q$ if some subsequence has the
same relative order as $q$. Otherwise it \emph{avoids} $q$. For instance,
a copy of $1324$ in $\pi$ consists of indices $i<j<k<\ell$ with
$\pi_i<\pi_k<\pi_j<\pi_\ell$. Write $\Av_n(q)$ for the avoiders of length $n$.

The classification of West \cite{West} and Stankova \cite{Sta94,Sta96}
gives just three counting sequences for patterns of length four, represented by
$1234$, $1342$ and $1324$. Gessel \cite{Gessel} and B\'ona \cite{B97}
obtained exact enumerations for the first two. For $1324$, Conway and
Guttmann \cite{CG} and then Conway, Guttmann and Zinn-Justin \cite{CGZ}
found numerical evidence for a stretched exponential factor in the
asymptotics. Analysis of the coefficients through length $50$ led the latter
authors to propose $|\Av_n(1324)|\sim K\mu^n\lambda^{\sqrt{n}}n^g$ with $0<\lambda<1$.
We will obtain a rigorous obstruction to rationality without assuming
any asymptotic formula.

In a 2019 preprint, B\'ona proved nonrationality for every pattern of length
at least three whose two ends are not the two extremes, and for every
pattern with the same counting sequence as such a pattern. He singled out $1324$ and its reverse $4231$ as the
shortest outstanding cases \cite[\S7]{Bona}. His more specific question
concerns a way of cutting a permutation into pieces.

\lead{Skew blocks.}
A \emph{skew cut} separates a nonempty prefix from a nonempty suffix
with every entry of the prefix larger than every entry of the suffix.
Cutting at all such positions gives the unique decomposition into
\emph{skew blocks}. A nonempty permutation with no skew cut is
\emph{skew indecomposable}.
Let $a_{n,k}$ count the members of $\Av_n(1324)$ with $k$ blocks,
$a_n=|\Av_n(1324)|$, $a_0=1$, and $b_n=a_{n,1}$.
\begin{theorem}\label{thm}
The ordinary generating function $A(z)=\sum_{n\ge0}a_nz^n$ is nonrational.
At its radius of convergence $\rho$ it satisfies $A(\rho)<4/3$.
Moreover $b_{n+1}\ge a_n$ for all $n\ge0$, and
\[
 a_{n,1}>a_{n,2}>\cdots>a_{n,n}\qquad(n\ge3).
\]
For $n=2$ the two counts are equal to one.
\end{theorem}
\noindent
For example, the $23$ avoiders of length four split into $12,7,3,1$
according to their number of skew blocks. Theorem~\ref{thm} explains
why the counts must decrease even when the totals are unknown.

Reversal gives the same generating function for $4231$. The theorem
leaves open the stronger questions of algebraicity and D-finiteness.
\nextpage{The reduction}
\pdfbookmark[1]{2  The skew-block reduction}{sec2}
\heading{2\quad Why join skew blocks?}
\noindent
The \emph{skew sum} $\alpha\ominus\beta$ places a copy of $\alpha$ before
and above a copy of $\beta$ in the plot. For example $1\ominus132=4132$.
The first and last points of a $1324$ form an increasing pair. Such a pair
cannot straddle a skew cut, so a skew sum avoids $1324$ exactly when
each summand does. Set $B(z)=\sum_{n\ge1}b_nz^n$. Unique decomposition
gives
\begin{equation}\label{sequence}
 \sum_{n\ge k}a_{n,k}z^n=B(z)^k,\qquad
 A(z)=\sum_{k\ge0}B(z)^k=\frac{1}{1-B(z)}.
\end{equation}

\lead{B\'ona's reduction.}
Write $F\preceq G$ when each coefficient of $F$ is at most the corresponding
coefficient of $G$. B\'ona \cite[Proposition 2.1 and \S\S4--5]{Bona}
reduces the monotonicity question to $B^2\preceq B$. Indeed multiplication
by $B^{k-1}$ gives $a_{n,k+1}\le a_{n,k}$ for every $k\ge1$.
For certain patterns he proves this by moving the last entry of the first
block to the end \cite[Lemma 4.1]{Bona}. This generalizes a bijection for
$132$ \cite[Lemma 3.2]{Bona}. The obstruction for $1324$
already occurs in length four. The move takes $4\mid132$ to $1324$ itself.

\lead{Pemantle's argument.}
B\'ona credits Robin Pemantle for the analytic step
in \cite[Theorem 5.1]{Bona} (personal communication of 17 January 2019,
cited there as reference~12). We give a short variant. If $A$ were rational, so would be $B=1-1/A$.
The radius $R$ of $B$ is positive by the Marcus--Tardos theorem
\cite{MT} and at most one since there is an increasing block of every
positive size. Now $B^2\preceq B$ implies $B(x)\le1$ for $0<x<R$.
Consequently $|B(z)|\le B(|z|)\le1$ throughout the open disk. This
contradicts the existence of a pole on $|z|=R$, which a rational function
of finite Taylor radius must have. This version uses the bound on the
whole disk to avoid having to locate a particular pole.

\lead{Two injections.}
We will prove the following coefficientwise inequalities, with
$c_r=|\Av_r(213)|$ and $C(t)=\sum_{r\ge0}c_rt^r$.
\begin{align}
 B^2+z(B-z)&\preceq B, \label{two}\\
 z C(B)&\preceq B. \label{many}
\end{align}
The first joins two blocks without changing their total length. A spare
family of outputs accounts for $z(B-z)$ and gives strict inequalities.
The second joins $r$ blocks with one extra entry. Its $c_r$ choices
correspond to possible relative orders of the $r$ block maxima.

B\'ona's Oberwolfach report \cite{OW} describes both the two-block
approach and a route via equality of exponential growth rates. The latter
also follows here, since \eqref{many} implies $zA\preceq B$. We give the
boundary estimate in Section~6 and the growth-rate comparison in Section~8.

\lead{What the injections must remember.}
In each block we start with the maximum and sweep out alternate columns
and rows. Every sweep ends at an already identified point. After we join
the lists of points, these ends will still be visible, one per active input. They tell us where to split
the lists again. This allows a simultaneous version of the domino
concatenation of Bevan, Brignall, Elvey Price and Pantone \cite[\S3.4]{BBEP}.
The comparison is explained after Lemma~\ref{avoid}.
\nextpage{The staircase}
\pdfbookmark[1]{3  A staircase starting at the maximum}{sec3}
\heading{3\quad A staircase starting at the maximum}
\noindent
Bevan, Brignall, Elvey Price and Pantone \cite[Proposition 2.1]{BBEP17}
placed $1324$-avoiders in a descending staircase with cells alternately
avoiding $213$ and $132$. Their greedy gridding \cite[Proposition 2.1]{BBEP}
puts as many points as possible into each successive cell. For our purpose
it is useful to start with a single point and let it determine each cut.

Plot one skew block with positions increasing to the right and values
upwards. Put its maximum alone in $C_1$. Given $C_i$, form $C_{i+1}$
from all unused points satisfying the following rule.
\[
\begin{array}{ll}
 i\ \text{odd} &\text{Take all points strictly left of the rightmost point of }C_i.\\
 i\ \text{even}&\text{Take all points strictly above the lowest point of }C_i.
\end{array}
\]
Stop when no points remain. Number rows from the top and columns from
the left. Two consecutive cells form a \emph{domino}. Its \emph{list}
reads the two cells together from left to right in a common column, or
from top to bottom in a common row.

\begin{center}
\begin{minipage}[c]{0.34\linewidth}
\centering
\begin{tikzpicture}[x=0.32cm,y=0.32cm]
\shaded{oddcell}{.5}{11.5}{3.5}{12.5}
\shaded{evencell}{.5}{6.5}{3.5}{11.5}
\shaded{oddcell}{3.5}{6.5}{10.5}{11.5}
\shaded{evencell}{3.5}{.5}{10.5}{6.5}
\shaded{oddcell}{10.5}{.5}{12.5}{6.5}
\draw[grid,thin] (.5,.5) rectangle (12.5,12.5);
\foreach \j in {3.5,10.5}{\draw[grid,thin] (\j,.5)--(\j,12.5);}
\foreach \j in {6.5,11.5}{\draw[grid,thin] (.5,\j)--(12.5,\j);}
\foreach \x/\y in {1/10,2/7,3/12,4/9,5/2,6/1,7/3,8/11,9/5,10/8,11/6,12/4}{
\fill[ink] (\x,\y) circle[radius=2.3pt];}
\foreach \y in {1,7,12}{\node[left,font=\scriptsize] at (.55,\y) {$\y$};}
\foreach \x in {1,3,10,12}{\node[below,font=\scriptsize] at (\x,.55) {$\x$};}
\end{tikzpicture}
\end{minipage}
\hfill
\begin{minipage}[c]{.635\linewidth}
\centering\small\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lll@{}}
\toprule
Step & Shared order & Values in that order\\
\midrule
$C_1,C_2$ & Column 1 & $10,7,\cx{\mathbf{12}}$\\
$C_2,C_3$ & Row 2    & $11,10,9,8,\cx{\mathbf{7}}$\\
$C_3,C_4$ & Column 2 & $9,2,1,3,11,5,\cx{\mathbf{8}}$\\
$C_4,C_5$ & Row 3    & $6,5,4,3,2,\cx{\mathbf{1}}$\\
\bottomrule
\end{tabular}
\end{minipage}
\end{center}
\Fig{1}{The block $10,7,12,9,2,1,3,11,5,8,6,4$. In each list the last
point (bold) is in the earlier cell. For instance, the lowest point of
$C_2$ has value $7$, so the unused values $9,11,8$ form $C_3$.}

\begin{lemma}\label{cells}
The rule exhausts the block with no empty intermediate cell. The cells
$C_{2j-1}$ and $C_{2j}$ occupy positions $(j,j)$ and $(j+1,j)$ in
(row, column) coordinates. Each list for $C_i,C_{i+1}$ ends in $C_i$.
If the block avoids $1324$, odd cells avoid $213$ and even cells avoid $132$.
\end{lemma}
\begin{proof}
Just after $C_i$ is formed, all unused points lie strictly southeast of
every earlier cell. They lie below $C_i$ for odd $i$ and to its right for
even $i$. This holds initially. At an odd step the points left over are
to the right of the whole column just read, and at an even step they are
below the whole row just read. This proves the invariant and the assertions
about the cells and list ends. An empty next cell with points still unused
would give a skew cut between the used and unused sets.

An even cell has a point northeast of it, the rightmost point in the
preceding cell. This would extend any $132$ to a $1324$. Similarly each
odd cell after the first has a point southwest of it, the lowest point
in the preceding cell, which would extend any $213$ to a $1324$.
\end{proof}

\lead{The graph interpretation.}
Join points forming increasing pairs. Then $C_i$ is exactly the layer
at distance $i-1$ from the maximum. Each point after $C_1$ has the
preceding witness as a neighbour, and edges cannot skip a cell. This
is the distance layering used by Enright, Stewart and Tardos
\cite[Theorem 2.4]{EST} for permutation graphs. Orient the graph and
its complement by increasing value. Both orientations are transitive,
and the maximum is a sink in both.
\nextpage{Joining and recovering}
\pdfbookmark[1]{4  Joining several blocks}{sec4}
\heading{4\quad Joining several blocks}
\noindent
Take $r\ge1$ ordered skew blocks $\pi_1,\ldots,\pi_r$ avoiding $1324$
and a permutation $\sigma\in\Av_r(213)$. Grid each block as in
Section~3, appending empty cells as necessary. Regard its points as
carrying the label of their input. Make a single permutation
$J_\sigma(\pi_1,\ldots,\pi_r)$ by specifying two total orders on these points.

\lead{Positions.}
Read columns from left to right. Within each column concatenate the
left-to-right lists from inputs $1,\ldots,r$, in that order.

\lead{Values.}
Read rows from top to bottom, assigning values from largest to smallest.
In every row after the first, concatenate the top-to-bottom lists in
input order. The first row consists of the $r$ maxima. Give them the
largest $r$ values in relative order $\sigma$ from left to right.

\smallskip
Each input retains its relative order. In every cell after $C_1$ the
contributions of the inputs form a skew sum, since earlier inputs come
both earlier in position and higher in value. We now erase the labels and
grid lines.
\begin{center}
\begin{tikzpicture}[x=0.425cm,y=0.425cm]
\begin{scope}[shift={(0,1.2)}]
\shaded{oddcell}{.5}{4.5}{2.5}{5.5}
\shaded{evencell}{.5}{2.5}{2.5}{4.5}
\shaded{oddcell}{2.5}{2.5}{4.5}{4.5}
\shaded{evencell}{2.5}{.5}{4.5}{2.5}
\shaded{oddcell}{4.5}{.5}{5.5}{2.5}
\draw[grid,thin] (.5,.5) rectangle (5.5,5.5);
\foreach \j in {2.5,4.5}{\draw[grid,thin] (\j,.5)--(\j,5.5) (.5,\j)--(5.5,\j);}
\foreach \x/\y in {1/3,2/5,3/1,4/4,5/2}{\pointA{\x}{\y}}
\node[teal] at (3,-2.1) {$\alpha=35142$};
\end{scope}
\node[ink] at (7.6,4.15) {$+$};
\begin{scope}[shift={(9.1,1.7)}]
\shaded{oddcell}{.5}{3.5}{2.5}{4.5}
\shaded{evencell}{.5}{1.5}{2.5}{3.5}
\shaded{oddcell}{2.5}{1.5}{4.5}{3.5}
\shaded{evencell}{2.5}{.5}{4.5}{1.5}
\draw[grid,thin] (.5,.5) rectangle (4.5,4.5);
\draw[grid,thin] (2.5,.5)--(2.5,4.5) (.5,1.5)--(4.5,1.5) (.5,3.5)--(4.5,3.5);
\foreach \x/\y in {1/2,2/4,3/1,4/3}{\pointB{\x}{\y}}
\node[rust] at (2.5,-2.6) {$\beta=2413$};
\end{scope}
\node[ink] at (16.2,4.1) {$\longrightarrow$};
\begin{scope}[shift={(18.5,-.7)}]
\shaded{oddcell}{.5}{7.5}{4.5}{9.5}
\shaded{evencell}{.5}{3.5}{4.5}{7.5}
\shaded{oddcell}{4.5}{3.5}{8.5}{7.5}
\shaded{evencell}{4.5}{.5}{8.5}{3.5}
\shaded{oddcell}{8.5}{.5}{9.5}{3.5}
\draw[grid,thin] (.5,.5) rectangle (9.5,9.5);
\foreach \j in {4.5,8.5}{\draw[grid,thin] (\j,.5)--(\j,9.5);}
\foreach \j in {3.5,7.5}{\draw[grid,thin] (.5,\j)--(9.5,\j);}
\foreach \x/\y in {1/6,2/9,5/2,6/7,9/3}{\pointA{\x}{\y}}
\foreach \x/\y in {3/4,4/8,7/1,8/5}{\pointB{\x}{\y}}
\node[ink] at (5,-.2) {$J_{21}(\alpha,\beta)=694827153$};
\end{scope}
\end{tikzpicture}
\end{center}
\Fig{2}{Two blocks joined with $\sigma=21$. Circles and squares indicate
the two inputs. Both have a point in $C_4$, but only the first reaches $C_5$.}

\begin{lemma}\label{decode}
For fixed $r$, the unmarked output determines $\sigma$ and all $r$ ordered inputs.
\end{lemma}
\begin{proof}
The $r$ largest entries give $C_1$ and $\sigma$. Label them $1,\ldots,r$
in position order. Suppose we have identified and labelled the cells through
$C_i$. The list for $C_i,C_{i+1}$ is a concatenation of the individual lists.
Every input present in $C_i$ ends its list with a point of $C_i$ by
Lemma~\ref{cells}. An input absent from $C_i$ contributes nothing, since
its staircase has ended.

Thus the last point of $C_i$ in the shared order is the end of the entire
list. Among unassigned points, those before this end are precisely $C_{i+1}$.
All later cells lie in later columns for odd $i$ or lower rows for even $i$.
This recovers the next cell even though its size was unknown.

Split the list just after the \emph{last point of each label in $C_i$}.
These ends, in label order, give the individual lists, so each new point
receives its label. Repeating until no points remain labels the whole
permutation. Read each label separately and replace its values by their
ranks to recover that input.
\end{proof}

\lead{A precedent for recovering labels.}
For $321$-avoiders, Albert, Atkinson, Brignall, Ru\v{s}kuc, Smith and West
\cite[proof of Proposition 7]{AABRSW} passed labels from one staircase
cell to the next to track intervals in position or value. Here we use
the last point of each label to recover a whole input list.
\nextpage{The local obstruction}
\pdfbookmark[1]{5  Why no new 1324 appears}{sec5}
\heading{5\quad Why no new $1324$ appears}
\noindent
First, here is the full recovery in Figure~2. Knowing only $r=2$ and
$694827153$, we begin with $9$ and $8$. The first column ends at $8$,
and $9$ tells us where to split it. We then know the two labels in $C_2$,
and the procedure continues.
\begin{center}
\small\renewcommand{\arraystretch}{1.09}
\begin{tabular}{@{}llll@{}}
\toprule
Read & Known $C_i$ by input & Recovered list & New $C_{i+1}$ by input\\
\midrule
Column 1 & $9\mid 8$ & $6,\mathbf{9}\mid4,\mathbf{8}$ & $6\mid4$\\
Row 2 & $6\mid4$ & $7,\mathbf{6}\mid5,\mathbf{4}$ & $7\mid5$\\
Column 2 & $7\mid5$ & $2,\mathbf{7}\mid1,\mathbf{5}$ & $2\mid1$\\
Row 3 & $2\mid1$ & $3,\mathbf{2}\mid\mathbf{1}$ & $3\mid\varnothing$\\
\bottomrule
\end{tabular}
\end{center}
\noindent
The inputs have values $6,9,2,7,3$ and $4,8,1,5$ in position order.
They standardize to $35142$ and $2413$, respectively.

\begin{lemma}\label{avoid}
The output $J_\sigma$ avoids $1324$. If $|\pi_1|\ge2$, it is also
skew indecomposable.
\end{lemma}
\begin{proof}
By Lemma~\ref{cells} the odd cells avoid $213$ and the even cells avoid
$132$. These conditions survive skew sums since $213$ and $132$ are
skew indecomposable. The top cell avoids $213$ by the choice of $\sigma$.

We use the localization of Bevan, Brignall, Elvey Price and Pantone
\cite[Proposition 2.1]{BBEP17}. The first and last points of a $1324$
enclose the entire occurrence in their rectangle. Cells at distance at
least two are strictly northwest and southeast of one another. Thus the
endpoints are in one cell or in consecutive cells, and their rectangle
meets no other occupied cell. One cell is impossible.

Call the even cell $L$ and the odd cell $U$. In a column $L$ lies below
$U$, and in a row $L$ is to its left. The minimum must be in $L$ and the
maximum in $U$. A single point in $L$ leaves a $213$ in $U$, and a single
point in $U$ leaves a $132$ in $L$. Thus each cell contributes an increasing
pair. In a column $L$ supplies ranks $1,2$, and in a row $L$ supplies
positions $1,2$. Hence their shared order alternates as follows.
\[
 \underbrace{L\ U\ L\ U}_{\text{column, left to right}}\qquad\qquad
 \underbrace{U\ L\ U\ L}_{\text{row, top to bottom}} .
\]
Both $L$ points come from a single input, since $L$ is a skew sum.
When $U\ne C_1$ its two points likewise come from a single input.
The lists are concatenated, so alternation forces these inputs to coincide,
contradicting avoidance there. For $U=C_1$ each input contributes only
one maximum, after all its $C_2$ points. No maximum can intervene
between the two selected $L$ points, again a contradiction.

Finally, no skew cut could split any input. If $|\pi_1|\ge2$, a point
of its $C_2$ precedes all $r$ maxima and is below all of them.
No skew cut separates an increasing pair, so all inputs are on the same side.
\end{proof}

\lead{The precedent for concatenation.}
In their proof about balanced dominoes, Bevan, Brignall, Elvey Price and
Pantone \cite[\S3.4, Proposition 3.6]{BBEP} concatenate arch configurations
of two dominoes and recover the pieces by splitting at a known length.
Here we concatenate along \emph{every} domino, with a separate choice
of the top order. Lemma~\ref{decode} recovers the boundaries without
knowledge of the lengths.
\nextpage{The two injections}
\pdfbookmark[1]{6  The two injections and the boundary value}{sec6}
\heading{6\quad The two injections and the boundary value}
\noindent
\textbf{\color{ink}Any number of blocks.}
For \eqref{many} take $r$ blocks of total length $n$ and choose
$\sigma\in\Av_r(213)$. Prepend to $J_\sigma$ a new point of rank $n+1-r$,
raising the old top $r$ values by one. When $r=0$ the result is the
singleton. For Figure~2 the construction gives
\[
 6,9,4,8,2,7,1,5,3\quad\longmapsto\quad
 \cx{\mathbf8},6,\cx{\mathbf{10}},4,\cx{\mathbf9},2,7,1,5,3 .
\]
The new first point is below precisely the $r$ maxima. It forms an increasing
pair with each, so every input lies on the same side of any proposed skew
cut as the new point. A $1324$ using this point would need a $213$
among the maxima, which is impossible. Counting entries larger than the
first recovers $r$. Delete the first point, standardize, and apply
Lemma~\ref{decode} to recover the remaining data. For each $r$ the inputs are counted by $c_rB^r$, and the new point
contributes $z$. Summing gives \eqref{many}.

\lead{Two blocks at the same total length.}
For \eqref{two} put
\[
 \Phi(\alpha,\beta)=
 \begin{cases}
 J_{21}(\alpha,\beta), & |\alpha|\ge2,\\
 \text{$\beta$ with a new maximum just after its maximum},&|\alpha|=1.
 \end{cases}
\]
The first case works by Lemmas~\ref{decode} and \ref{avoid}. In the
second, the two highest entries are adjacent and increasing, so a skew
cut could not separate them and would induce a cut of $\beta$. A new copy
of $1324$ would have to use both maxima, since otherwise the old maximum
could replace the new one. But the two highest entries of $1324$ are
nonadjacent. Deleting the new maximum recovers $\beta$.

The highest two values are decreasing in the first case and increasing
in the second. A third, disjoint family comes from the preceding
construction with $r=1$ and a block of length at least two. Its highest
two values are increasing and nonadjacent, since a nonsingleton block
cannot begin with its maximum. The two cases of $\Phi$ together account for $B^2$,
and this third family gives $z(B-z)$, proving \eqref{two}.

\begin{proof}[Proof of Theorem~\ref{thm}]
The coefficients of $B-B^2$ are positive at degree one and every degree
at least three by \eqref{two}, and zero at degree two. Multiplying by
$B^{k-1}$ proves the strict inequalities. For $k\ge2$ and $n>k$ one can
use the linear term of $B-B^2$ since $[z^{n-1}]B^{k-1}>0$.
Also $c_r\ge1$, so $zA\preceq z C(B)\preceq B$.

We have $0<\rho\le1$ by \cite{MT} and the decreasing permutations.
For $0<x<\rho$, $xA(x)\le B(x)=1-1/A(x)<1$. Thus $\rho A(\rho)\le1$ by monotone convergence. To sharpen this, truncate $C$ at
degree $m$ to obtain $C_m$. Differentiating \eqref{many} coefficientwise
after truncation yields
\[
 B'(x)\ge C_m(B(x))+x C_m'(B(x))B'(x).
\]
Divide by $0<B'(x)\le A'(x)<\infty$ and let $x\uparrow\rho$, then
$m\to\infty$. This gives $\rho C'(B(\rho))\le1$ by monotone convergence.
The series $C$ is Catalan by the classical enumeration of stack-sortable
permutations \cite[\S2.2.1]{Knuth}, since complement takes $231$ to $213$.
Indeed, in a $213$-avoider all entries before the minimum exceed all entries
after it, and the two parts are arbitrary $213$-avoiders. Thus $C=1+tC^2$,
so $C(t)=2/(1+\sqrt{1-4t})$ and $C'(1/4)=\infty$. Hence $B(\rho)<1/4$
and $A(\rho)<4/3$. Nonrationality follows from Section~2, or directly
from $|A(z)|\le A(\rho)$ on the open disk.
\end{proof}
\nextpage{Other forbidden patterns}
\pdfbookmark[1]{7  Other forbidden patterns}{sec7}
\heading{7\quad An extension to families of patterns}
\noindent
The \emph{direct sum} $\gamma\oplus\delta$ puts $\gamma$ before and below
$\delta$. A permutation is \emph{sum indecomposable} if it admits no
direct-sum split into two nonempty parts. The hypothesis below concerns
this order, even though we continue to count skew blocks.

\begin{theorem}\label{general}
Let $\mathcal T$ be any nonempty set of sum indecomposable permutations,
each of length at least two. The conclusions of Theorem~\ref{thm}
and both \eqref{two} and \eqref{many}, with the same Catalan series $C$,
hold for the class
\[
 \Av\bigl(\{1\oplus\tau\oplus1:\tau\in\mathcal T\}\bigr)
\]
of permutations avoiding every indicated pattern.
\end{theorem}

\noindent
Taking $\tau=21$ recovers $1324$. The three possibilities of length three
are $231,312,321$, giving $13425,14235,14325$. We may forbid any or
all of these at once.

\begin{proof}
Fix $q=1\oplus\tau\oplus1$ in the forbidden set. The endpoints of $q$
again force any occurrence in a skew sum to lie in one summand. In the
staircase of a single input the witnesses of Lemma~\ref{cells} show that
each odd cell avoids $\tau\oplus1$ and each even cell avoids $1\oplus\tau$.
Both shorter patterns are skew indecomposable. Also $\tau$ contains an
inversion, so $\tau\oplus1$ contains $213$. Thus these cell restrictions
survive in $J_\sigma$, including in its top cell.

Suppose $J_\sigma$ contains $q$. By the endpoint rectangle argument
of Lemma~\ref{avoid}, it must meet two adjacent cells $L,U$ with the
minimum in $L$ and the maximum in $U$. Each must contribute at least
two points, or the other would contain its forbidden shorter pattern.

Every selected point in $L$ other than the minimum forms an increasing
pair with the minimum. Thus all selected $L$ points have one input label.
Similarly all selected $U$ points have one label when $U\ne C_1$.
If the labels coincide we already have an occurrence in that input.
Otherwise the groups are separated in the shared order by concatenation.
The endpoints force all selected $L$ points to be southwest of all
selected $U$ points. This also holds for $U=C_1$, since no maximum can
intervene between selected $L$ points and the first point belongs to $L$.
Deleting the endpoints leaves a nonempty group on each side of a direct-sum
split of $\tau$, a contradiction.

An occurrence using the new first point of \eqref{many} would require
$\tau\oplus1$ among the maxima. In the singleton case of $\Phi$, the
two highest values of $q$ are nonadjacent since $\tau$ cannot end in its
maximum. Thus both injections work simultaneously for all the patterns.
Avoiding just one of them gives the required exponential upper bound
by \cite{MT}. The rest of the proof is unchanged.
\end{proof}

\lead{Where the construction fails.}
With $\tau=21\oplus21$ the forbidden pattern is $132546$.
Both $15324$ and $1324$ are allowed skew blocks, yet
\[
 J_{21}(15324,1324)=4\,9\,\cx{\mathbf1\,\mathbf3\,\mathbf2}\,8\,
                      \cx{\mathbf6\,\mathbf5\,\mathbf7}.
\]
The six bold entries form $132546$. The example rules out this map
for that pattern. It gives no obstruction to a different injection for $132546$.
\nextpage{Consequences and context}
\pdfbookmark[1]{8  Growth and the history of the construction}{sec8}
\heading{8\quad Growth and the history of the construction}
\noindent
For either theorem, the limit $L=\lim_{n\to\infty}a_n^{1/n}$ exists.
Indeed $a_{m+n}\ge a_ma_n$ by taking skew sums, so Arratia's argument
\cite{Arr} applies by Fekete's lemma and the bound of Marcus and Tardos
\cite{MT}. Thus $L=1/\rho$. Since $a_{n-1}\le b_n\le a_n$,
the two sequences have the same exponential growth rate. In particular
$A$ and $B$ have the same radius, and we have shown
\[
 \lim_{n\to\infty} b_n^{1/n}=L,\qquad
 \sum_{n\ge0}\frac{a_n}{L^n}<\frac43,\qquad a_n=o(L^n).
\]
In the terminology of Flajolet and Sedgewick \cite[\S\S V.2, VI.9]{FS}
and B\'ona \cite[\S6]{Bona}, the sequence construction \eqref{sequence}
is subcritical, since $B$ takes a value strictly less than one at its radius.

\lead{From two colours to a staircase.}
Claesson, Jel\'{\i}nek and Steingr\'{\i}msson \cite[Lemma 3 and its application]{CJS}
gave a colouring of every $1324$-avoider as a merge of a $132$-avoider
and a $213$-avoider. B\'ona \cite{B14,B15} recorded types of points in
position order and value order. Bevan \cite[\S2]{Bevan} interleaved trees
of alternating colours horizontally and vertically to build a subclass.
Bevan, Brignall, Elvey Price and Pantone explicitly trace their staircase
to these ideas \cite[\S2]{BBEP17}. Taking the even cells together and the odd cells together in their
staircase gives a colouring with the same avoidance properties.

\lead{Reading adjacent cells.}
For the monotone staircases of $321$-avoiders, Albert, Brignall,
Ru\v{s}kuc and Vatter \cite[\S\S2--3]{ABRV} encoded adjacent cells by
\emph{domino factors}, words recording cell membership in a common order.
Our row order is reversed relative to theirs, and our cells have internal
permutations. Thus we concatenate lists of actual points. Related work
on the growth of $\Av(1324)$ includes Norton's joint treatment of both
neighbours of a connecting cell \cite{Norton} and Brignall's refinement of
the permitted interleavings by shuffle automata \cite{Brignall}.

\lead{Endpoint and inflation arguments.}
For a decreasing middle pattern $\tau$, B\'ona \cite[Lemmas 2.1 and 3.1]{B26}
uses the same endpoint rectangle on a different staircase and proves that
increasing inflations preserve avoidance when the forbidden pattern has no
nontrivial increasing interval. The singleton case of $\Phi$ inflates just
the maximum by $12$, replacing it by an increasing pair of consecutive
values in consecutive positions. For Theorem~\ref{general} this works even if there
are increasing intervals elsewhere in the pattern.

\lead{What the construction adds.}
The single maximum at the start of each staircase does two jobs. It
determines the first list boundary, and it can be placed in any
$213$-avoiding order among the other maxima. The list boundaries give
the inverse for $\Phi$. The freedom to order the maxima is what brings
the Catalan series into \eqref{many}.

\lead{Checks and provenance.}
The accompanying Python program checks the inverse, avoidance and skew
indecomposability for all $1{,}163{,}951$ ordered pairs for $1324$ through
total size $11$ and $196{,}134$ pairs across the three length-five examples
through size $9$. For \eqref{many} it checks all $55{,}837$ inputs for
$1324$ through total size $8$, testing distinctness directly. The proofs
are independent of these computations.

\smallskip
\noindent\textit{This proposed proof, exposition and code were generated by
OpenAI's ChatGPT in response to a request to solve B\'ona's problem.
The draft is offered for independent verification, further literature
checks and development.}
\nextpage{References}
\pdfbookmark[1]{References}{references}
\begingroup
\renewcommand{\refname}{\large\color{ink}References}

\endgroup

\footnotesize
\begin{thebibliography}{99}
\setlength{\itemsep}{4.6pt}\setlength{\parskip}{0pt}
\setlength{\parsep}{0pt}
\item[]\hspace{-\leftmargin}\textit{Titles link to the sources. Where an arXiv version is listed, internal references use its numbering.}
\bibitem{AABRSW}
M.~H. Albert, M.~D. Atkinson, R. Brignall, N. Ru\v{s}kuc, R. Smith and J. West.
\doi{10.37236/413}{Growth rates for subclasses of $\Av(321)$}.
\emph{Electron. J. Combin.} \textbf{17} (2010), R141. \arxiv{0903.1999}.
\bibitem{ABRV}
M.~H. Albert, R. Brignall, N. Ru\v{s}kuc and V. Vatter.
\doi{10.1016/j.ejc.2019.01.001}{Rationality for subclasses of $321$-avoiding permutations}.
\emph{European J. Combin.} \textbf{78} (2019), 44--72. \arxiv{1602.00672}.
\bibitem{Arr}
R. Arratia. \doi{10.37236/1477}{On the Stanley--Wilf conjecture for the number of permutations avoiding a given pattern}.
\emph{Electron. J. Combin.} \textbf{6} (1999), N1.
\bibitem{Bevan}
D. Bevan. \doi{10.1112/jlms/jdv020}{Permutations avoiding $1324$ and patterns in \L{}ukasiewicz paths}.
\emph{J. London Math. Soc.} (2) \textbf{92} (2015), 105--122.
\bibitem{BBEP17}
D. Bevan, R. Brignall, A. Elvey Price and J. Pantone.
\doi{10.1016/j.endm.2017.06.029}{Staircases, dominoes, and the growth rate of $1324$-avoiders}.
\emph{Electron. Notes Discrete Math.} \textbf{61} (2017), 123--129.
\bibitem{BBEP}
D. Bevan, R. Brignall, A. Elvey Price and J. Pantone.
\doi{10.1016/j.ejc.2020.103115}{A structural characterisation of $\Av(1324)$ and new bounds on its growth rate}.
\emph{European J. Combin.} \textbf{88} (2020), 103115. \arxiv{1711.10325}.
\bibitem{B97}
M. B\'ona. \doi{10.1006/jcta.1997.2800}{Exact enumeration of $1342$-avoiding permutations: A close link with labeled trees and planar maps}.
\emph{J. Combin. Theory Ser. A} \textbf{80} (1997), 257--272.
\bibitem{B14}
M. B\'ona. \doi{10.1017/S0963548314000091}{A new upper bound for $1324$-avoiding permutations}.
\emph{Combin. Probab. Comput.} \textbf{23} (2014), 717--724.
\bibitem{B15}
M. B\'ona. \doi{10.1007/s40879-014-0020-6}{A new record for $1324$-avoiding permutations}.
\emph{European J. Math.} \textbf{1} (2015), 198--206.
\bibitem{Bona}
M. B\'ona. \doi{10.1016/j.ejc.2019.103020}{Supercritical sequences, and the nonrationality of most principal permutation classes}.
\emph{European J. Combin.} \textbf{83} (2020), 103020. Preprint under the title
\emph{Most principal permutation classes have nonrational generating functions}, \arxiv{1901.08506} (2019).
\bibitem{OW}
M. B\'ona. \doi{10.4171/OWR/2024/6}{Negative results}. In \emph{Mini-Workshop: Permutation Patterns},
\emph{Oberwolfach Rep.} \textbf{21} (2024), report 6/2024, 279--280.
\bibitem{B26}
M. B\'ona. \href{https://arxiv.org/abs/2611.38547}{Strict inequalities for Stanley--Wilf limits}.
\arxiv{2611.38547} (2026).
\bibitem{Brignall}
R. Brignall. \href{https://arxiv.org/abs/2610.02535}{Shuffle automata and the growth of $1324$-avoiding permutations}.
\arxiv{2610.02535} (2026).
\bibitem{CJS}
A. Claesson, V. Jel\'{\i}nek and E. Steingr\'{\i}msson.
\doi{10.1016/j.jcta.2012.05.006}{Upper bounds for the Stanley--Wilf limit of $1324$ and other layered patterns}.
\emph{J. Combin. Theory Ser. A} \textbf{119} (2012), 1680--1691. \arxiv{1111.5736}.
\bibitem{CG}
A.~R. Conway and A.~J. Guttmann. \doi{10.1016/j.aam.2014.12.004}{On $1324$-avoiding permutations}.
\emph{Adv. Appl. Math.} \textbf{64} (2015), 50--69.
\bibitem{CGZ}
A.~R. Conway, A.~J. Guttmann and P. Zinn-Justin.
\doi{10.1016/j.aam.2018.01.002}{$1324$-avoiding permutations revisited}.
\emph{Adv. Appl. Math.} \textbf{96} (2018), 312--333.
\bibitem{EST}
J. Enright, L. Stewart and G. Tardos.
\doi{10.1137/13090465X}{On list coloring and list homomorphism of permutation and interval graphs}.
\emph{SIAM J. Discrete Math.} \textbf{28} (2014), 1675--1685.
\bibitem{FS}
P. Flajolet and R. Sedgewick. \doi{10.1017/CBO9780511801655}{\emph{Analytic Combinatorics}}.
Cambridge University Press, 2009.
\bibitem{Gessel}
I.~M. Gessel. \doi{10.1016/0097-3165(90)90060-A}{Symmetric functions and $P$-recursiveness}.
\emph{J. Combin. Theory Ser. A} \textbf{53} (1990), 257--285.
\bibitem{Knuth}
D.~E. Knuth. \href{https://cs.stanford.edu/~knuth/taocp.html}{\emph{The Art of Computer Programming}, vol.~1, \emph{Fundamental Algorithms}}.
Addison--Wesley, 1968.
\bibitem{MT}
A. Marcus and G. Tardos.
\doi{10.1016/j.jcta.2004.04.002}{Excluded permutation matrices and the Stanley--Wilf conjecture}.
\emph{J. Combin. Theory Ser. A} \textbf{107} (2004), 153--160.
\bibitem{Norton}
C.~C. Norton. \href{https://arxiv.org/abs/2608.20292}{A new lower bound for the growth rate of $\Av(1324)$}.
\arxiv{2608.20292} (2026).
\bibitem{Sta94}
Z. Stankova. \doi{10.1016/0012-365X(94)90242-9}{Forbidden subsequences}. \emph{Discrete Math.} \textbf{132} (1994), 291--316.
\bibitem{Sta96}
Z. Stankova. \doi{10.1006/eujc.1996.0044}{Classification of forbidden subsequences of length $4$}.
\emph{European J. Combin.} \textbf{17} (1996), 501--517.
\bibitem{West}
J. West. \doi{10.1016/S0012-365X(96)83023-8}{Generating trees and forbidden subsequences}.
\emph{Discrete Math.} \textbf{157} (1996), 363--374.
\end{thebibliography}
\end{document}